\documentclass[11pt]{amsart}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\RR}{\mathcal R}
\newcommand{\HH}{\mathcal H}
\newcommand{\II}{\mathcal I}
\newcommand{\res}{\widehat r}
\newcommand{\ind}{\mathbf 1}
\newcommand{\sgn}{\operatorname{sgn}}
\title[Joint height-constrained matching in Kolakoski]{Joint Height-Constrained Matching and Quantitative Density Obstructions in the Classical Kolakoski Sequence}
\author{Chunqing Liu}
\author{Chuyu Liu}
\subjclass[2020]{Primary 68R15; Secondary 05C70, 90C27, 11B83}
\keywords{Kolakoski sequence, discrepancy, integer heights, matching, integral flow, dynamic programming, letter frequency}
\date{}
\begin{document}
\begin{abstract}
Let \(K\) be the classical initialized Kolakoski sequence, \(B(t)\) its prefix sum, and \(D(t)=2B(t)-3t\). For every integer cut \(t\ge2\) we construct simultaneous partial opposite-letter matchings with auxiliary caps in the two adjacent-pair offsets of the actual prefix. Their augmented union has a single path monotone in the integer discrepancy height. At each internal height, prescribed roots for the next expansion can be incorporated into this path, with at most five vertices retained. This provides a physical shared reserve rather than independent colour-wise capacities. For a positive integer source-height radius \(R\), or \(R=\infty\), let \(\res_R(t)\) be the minimum number of unmatched next-row pure runs whose roots are outside this designated reserve. We give an exact integral flow optimization jointly over both colours and the admissible cap choices, and an exact two-coordinate dynamic program when \(R=\infty\). Writing \(M=\limsup_n|D(n)|/n\), the literal nonlinear clock yields
\[
 \limsup_{t\to\infty}\frac{\res_R(t)}{t}\ge\frac{M^2}{2},
 \qquad
 \limsup_{j\to\infty}\frac{1}{2^{2j}}
 \sum_{t=2^j}^{2^{j+1}-1}\res_R(t)\ge\frac{M^4}{28}.
\]
For unrestricted height radius, sublinear residual, equivalently vanishing normalized dyadic residual, is equivalent to letter frequency one half. An upper bound on the actual optimized residual sufficient for the conjecture remains open.
\end{abstract}
\maketitle

\section{Introduction}
The initialized Kolakoski sequence \(K=122112122122\cdots\) agrees with its own sequence of maximal constant run lengths. Its historical origin lies in Oldenburger's exponent trajectories \cite{oldenburger} and Kolakoski's Problem 5304 \cite{kolakoski}. Keane's question \cite[p.~50]{keane}, recorded explicitly in Chv\'atal's report \cite[Section 0]{chvatal}, asks whether the limiting frequency of the letter one exists and equals \(1/2\). We use zero-based indices and put
\[
 B(t)=\sum_{a<t}K_a,\qquad D(t)=2B(t)-3t,\qquad
 M=\limsup_{t\to\infty}\frac{|D(t)|}{t}.
\]
Thus the conjecture is \(M=0\). The run generated by index \(a\) occupies \([B(a),B(a+1))\) and carries the letter \(1+(a\bmod2)\). The time scale is itself a function of the signed counts.

Run-length index trees and derivative graphs have an established role in frequency estimates, including Chv\'atal's aligned-row construction \cite[Section 1]{chvatal} and Nilsson's tree and later transducer approach \cite[Section 2]{nilsson}\cite[Sections 2--3]{nilssonfreq}. Della Corte \cite[Theorem 23]{della} gave sufficient conditions for half-density in terms of iterative prefix regularity subject to additional hypotheses, including existence of a limiting frequency. Hammam \cite[Sections 2--3]{hammam} studied discrepancy relations involving parity and prefix sums. The depth-based estimates of Rao \cite{rao} and Nilsson \cite{nilssonfreq} are recorded in the uniform smooth-word form by Cassaigne and Henry \cite[Proposition 5.1]{ch}; in particular they imply \(M\le1/6250\). These are bounds, not convergence of the frequency.

Hall's theorem \cite{hall} and the classical flow and transportation theory of Ford and Fulkerson \cite{ff56,ff57,ffbook} give exact combinatorial methods once admissible edges and capacities are specified. For words, the shuffle-square results of Kilpatrick \cite[Theorem 1.3 and Corollary 6.2]{kilpatrick} and Zwierzy\'nski \cite[Section 7]{zwierzynski} concern equal-letter partitions into increasing supports rather than the opposite-letter balance of two run-length scales considered here.

Our earlier interval-discrepancy results \cite[Theorems 1--2 and Corollary 1]{liuinterval} imply that for each discrepancy threshold there is a threshold-dependent finite length bound and a positive lower density of witnessing starts. In particular, a matching of opposite letters with fixed bounded distances must leave a positive density of unmatched sites. In \cite[Theorems 5.1 and 6.1]{liucuts} we construct a single pair of infinite matchings attaining a simultaneous two-scale crossing optimum, with an optimal unshared-crossing defect determined up to bounded error. Here instead we allow the graph to depend on the finite cut, preserve an integer source height, and minimize the free target runs outside a designated common-path reserve. Neither a crossing count nor the unshared-crossing defect of \cite{liucuts} is the present objective. The actual-prefix positive eigenlaws and multiscale energy and ordinary-ancestor rank inequalities of \cite[Theorems 3.1, 4.1 and 5.1]{liueigen} are complementary analytic results, not assumptions of the present proof. In \cite[Theorems 3.2, 3.3, 4.2 and 7.1]{liulifetime} we study globally ordered finite pure-pair ancestries and the signed stock associated with unequal lifetimes, and obtain a three-colour conservation law on a different allocation. The present cutwise optimization instead couples the two target colours at raw unit-step heights through one common source path. Neither lifetime allocation is used here, and its stock is not added to ours.

Two especially close comparisons are the public notes of Paglino. In \cite{pgtiles} one greedy parity matching of identical phased tiles is simultaneously maximal at all thresholds of the \emph{expansion depth} on specified iterated prefixes. The permitted edges in our problem instead connect opposite letters, use the raw integer lower discrepancy level, and couple two physical colours through the designated source path; neither matching is a restriction of the other. Paglino also proved the unboundedness of \(D(B(t))-\lambda D(t)\) for every real \(\lambda\) \cite[Corollary 2(a)]{pglinear}. Our quantitative necessary bounds have a different normalization and concern an exactly realizable matching deficiency, not unboundedness of a difference of discrepancies.

The difficulty comes before using flow integrality: opposite target colours must be supplied together by one actual source path. Counting all conceivable vertices at a height separately in each colour can exceed the common quota and change the signed coefficient. We construct this common reserve at every raw cut, without assuming planarity or waiting for special zero cuts. The switches replace their former edges; no prior paid slot is counted again. The two conclusions are an exact finite integer optimization (Theorem~\ref{thm:integer}) and its quantitative consequences for the limiting discrepancy (Theorem~\ref{thm:threshold}). At the critical positive-source coefficient \(3/2\), it matters to retain the exact nonlinear clock \(B(t)/t=3/2+D(t)/(2t)\), not a fixed nominal expansion factor.

\section{Source heights and a common path}
Fix \(t\ge2\). Vertices are actual integer positions in \([0,t)\). Define
\begin{equation}\label{eq:height}
 \sigma(a)=2K_a-3,\qquad
 \ell(a)=\min\{D(a),D(a+1)\},\qquad
 \tau(a)=(-1)^a\sigma(a).
\end{equation}
The integer \(\ell(a)\) is the lower endpoint of the raw unit step of \(D\). Since \(D(a)\equiv a\pmod2\),
\begin{equation}\label{eq:parity}
 \ell(a)=D(a)-\ind_{\{K_a=1\}},\qquad
 \tau(a)=(-1)^{\ell(a)} .
\end{equation}
An edge connecting opposite letters at equal level thus joins opposite raw parities.

For offset \(o=0,1\), let \(r_o\) be the largest integer at most \(t\) of parity \(o\). Tile \([o,r_o)\) by consecutive pairs \((a,a+1)\) starting at parity \(o\). Each vertex in that interval has one slot of offset \(o\). Only vertex \(0\) lacks its offset-1 slot and only vertex \(t-1\) lacks its offset-\((t-1\bmod2)\) slot; the exposed vertices are distinct. An ordinary edge of an offset joins two distinct vertices of opposite letters and opposite raw parity using their slots in that offset. A \emph{cap} is an auxiliary edge on a complete literal equal-letter pair of one offset, occupying its otherwise unused slots for traversal of the augmented graph. A cap is not an ordinary opposite-letter payment. The two offsets are distinct slots, not two uses of one slot.

Initially retain every literal mixed pair in its offset as an ordinary edge. Its two steps have the same level. Each pure pair \(11\) or \(22\) has band \(h=\min(D(a),D(a+2))\), with levels \(h,h+1\). Opposite pure pairs of the same band and offset can be paid by joining the first vertex of each to the second vertex of the other. Both edges preserve their original levels and join opposite raw parities.

Put
\begin{equation}\label{eq:HI}
 \begin{split}
 m&=\ell(t-1),\qquad d=\sgn(m+1),\\
 \HH&=[\min(-1,m),\max(-1,m))\cap\Z,\\
 \II&=(\min(-1,m),\max(-1,m))\cap\Z .
 \end{split}
\end{equation}
Here \(\II\) is the set of internal levels; both sets are empty when \(m=-1\).

\begin{lemma}[Freedom of the cap representatives]\label{lem:cap}
For each band \(h\in\HH\) choose any actual literal pure pair of sign \(d\) in band \(h\) and offset \(h\bmod2\). All such choices are simultaneously possible, independently across bands. With these pairs as caps, there are ordinary matchings of the remaining slots in both offsets, preserving \(\ell\). The augmented union consists of one path from \(0\) to \(t-1\) whose cap crossings traverse the levels monotonically from \(-1\) to \(m\), and a collection of ordinary cycles.
\end{lemma}
\begin{proof}
Observe the discrepancy at the complete-pair boundaries of offset \(o\). This is a walk on the integers of parity \(o\), with increments \(-2,0,2\). At a fixed band \(h\equiv o\pmod2\), the signed number of pure crossings telescopes as the change of the indicator of being above the band. It is \(+1\) or \(-1\) on the oriented net interval from \(D(o)\) to \(D(r_o)\), and zero otherwise.

The initial heights are \(D(0)=0,D(1)=-1\), while the two final heights \(D(t),D(t-1)\) are \(m,m+1\) in parity order. If \(m>-1\), the nonempty net intervals are upward and together their bands are \(-1,0,\ldots,m-1\). If \(m<-1\), the nonempty net intervals are downward and their bands are \(m,\ldots,-2\). If \(m=-1\), both are empty. In all cases the net bands are exactly \(\HH\) with sign \(d\).

Each net band has a majority candidate. Select any one there; then the remaining opposite pure pairs of each band and offset have equal populations and can be paid by the height-preserving edges above. Distinct literal equal-letter pairs anywhere in the two offsets cannot share a raw vertex, as that would require a triple of equal consecutive letters in \(K\). Hence all cap choices are compatible.

Temporarily remove the caps. At an internal level \(h\), exactly two ordinary slots are missing, those of the caps at \(h-1,h\), of different offsets and on distinct vertices of sign \(d\). All other vertices at that level have degree two. The finite multigraph therefore has exactly one path between its two degree-one vertices; its remaining components are cycles. Edge offsets and letters alternate along the path and cycles. Two edges of different colours with identical endpoints count as a two-edge cycle.

At an endpoint level, one missing slot comes from the adjacent cap and the other from the exposed vertex. If both are at the same vertex, its path is isolated. When \(m=-1\) there are no caps and the two distinct exposed vertices at that common level give a path. All other levels have no missing slots and hence only cycles. Restoring the caps joins the distinguished paths in the indicated monotone height order, leaving all other components ordinary cycles. No planar order of the ordinary edges is needed.
\end{proof}

\begin{definition}[Official reserve]\label{def:reserve}
At each internal level choose genuine letter-two vertices as follows. If \(d=1\), the two cap endpoints at that level are fixed reserve roots; designate at most one additional vertex of letter two at that whole level. If \(d=-1\), the endpoints are ones and one may designate at most two vertices of letter two at the whole level. Whole level means all actual vertices with that original \(\ell\), regardless of which component initially contains them. The union of these fixed and optional designations is denoted by \(\RR_t\). Endpoint-level vertices and any additional vertices retained solely to connect the path are not counted. The optional bound is one common total at a level, not separately in each future target colour.
\end{definition}

\begin{lemma}[Whole-level reserve realization]\label{lem:reserve}
Every official reserve is realized on one augmented path with the cap representatives unchanged, by replacing ordinary edges at equal height. The resulting path has at most five vertices at each internal level and at most three at each endpoint level, hence size at most \(5|\II|+6\). Define \(s(a)=-(-1)^a\). For every \(\epsilon\in\{-1,1\}\),
\begin{equation}\label{eq:budget}
 \#\{a\in\RR_t:s(a)=\epsilon\}
 \le \frac32 D(t)_+ + (-D(t))_+ +O(1)
\end{equation}
with a uniform constant, where \(x_+=\max(x,0)\).
\end{lemma}
\begin{proof}
At a fixed internal level the path has distinct endpoints of sign \(d\). Thus it has an odd number of vertices, at least three, and an edge of each offset. To include a designated vertex on an ordinary cycle, cut a path edge \((u,v)\) and an edge \((x,y)\) of that cycle in the same offset. Orient the latter to make \(x,y\) opposite in letter to \(u,v\), respectively. Insert \((u,x),(y,v)\) in place of the two cut edges. Every endpoint slot is used once, and all new edges preserve opposite letters and, by \eqref{eq:parity}, opposite parities at the same original level. The cycle minus its cut edge is a path whose first and last edges have the other offset. Thus this operation inserts all of its vertices into the alternating path without changing its endpoints. Splice each cycle containing designated vertices just once. Separate levels use disjoint slots.

List the enlarged level path as \(v_0,\ldots,v_{2k}\) in traversal order. For \(d=1\), the letter-two vertices have even indices. If the additional chosen vertex is \(v_i\), retain \(v_0,v_{i-1},v_i,v_{i+1},v_{2k}\); with none, retain \(v_0,v_1,v_{2k}\). For \(d=-1\), the letter-two vertices have odd indices. If there is one chosen index \(i\), retain \(v_0,v_i,v_{2k}\); for two \(i<j\), retain \(v_0,v_i,v_{i+1},v_j,v_{2k}\). With none, retain any one odd-index vertex and the endpoints, without designating this extra vertex.

Every gap between successive retained indices is odd. Release all old edges of the path and join each pair of successive retained vertices by the offset of the first old edge of its gap. All omitted vertices within a gap are even in number and alternating in letter; pair them consecutively in both offsets. The latter form disjoint two-edge ordinary cycles. These replacements preserve all slots, cap incidences, equal heights and opposite signs and parities. Endpoint paths can be treated similarly, retaining one vertex if isolated, the two endpoints if their letters differ, and the first, second and final vertices otherwise. No additional roots are designated there.

The simultaneous replacement gives the same single level-monotone augmented path. At letter-two vertices \eqref{eq:parity} implies \(s(a)=-(-1)^{\ell(a)}\); the sign in the next row alternates with the level. In positive direction there are at most three official roots per internal level, in negative direction at most two. The number of internal levels differs from \(|D(t)|\) by at most a constant since \(|m-D(t)|\le1\). Counting levels of a specified parity gives \eqref{eq:budget}. If there are no internal levels, the left-hand side is zero.
\end{proof}

\section{An exact joint finite optimization}
Every source letter \(a<t\) with \(K_a=2\) is the unique root of a complete literal target pure run at \(B(a),B(a)+1\), with sign \(s(a)\) and target colour \(c(a)=B(a)\bmod2\). Conversely every complete pure pair in the target prefix \([0,B(t))\) is a length-two run and arises this way. Keep every literal mixed target pair in its own offset, including a possible mixed pair across \(B(t)\), since that cut is between opposite runs. Allocate target pure pairs afresh. Outside the cut, pure roots can remain free. Two opposite pure runs of the same target colour are paid by the two crossed-ordinal physical edges, using both slots of each in its own colour.

For \(R\in\Z_{>0}\cup\{\infty\}\), permit a payment only between opposite target signs and identical colours with source levels differing by at most \(R\), and never across \(B(t)\). The condition is not a raw-distance bound or a bound on target heights. Radius \(1\) means adjacent source heights; radius \(\infty\) is unrestricted.

\begin{definition}[All-cut signed matching deficiency]\label{def:defect}
Let \(\res_R(t)\) be the minimum number of unpaired complete target pure runs whose roots are outside \(\RR_t\). Minimize jointly over actual cap representatives, permitted optional reserve selections, and permitted target pure pairings. A feasible choice consists of one actual source path and one actual target matching, using their respective physical slots. Graphs chosen at different cuts need not extend to one infinite graph. Every unpaired run rooted at an undesignated connector or endpoint path is counted, unless its root is in the official reserve.
\end{definition}

This is a finite minimum, with \(0\le\res_R(t)\le t\) (one may leave every target pure run free). It is nonincreasing in \(R\). Put
\begin{equation}\label{eq:bin}
 N_{h,c}=\#\{a<t:K_a=2,\ \ell(a)=h,\ c(a)=c\},
 \qquad e_h=-(-1)^h.
\end{equation}
All roots of bin \((h,c)\) have sign \(e_h\).

If \(d=1\), each cap at band \(h\) is a pure \(22\) pair. Its two source endpoints, at \(h,h+1\), have the same target colour since \(B(a+1)=B(a)+2\) at its start \(a\). Let \(C_h\subseteq\{0,1\}\) be the nonempty set of available target colours of the starts of actual candidate caps of that band. Choose \(c_h\in C_h\) for every band. By Lemma~\ref{lem:cap} any such chain is realized by choosing one suitable representative per band. The fixed-root counts at every internal level are exactly
\begin{equation}\label{eq:fixed}
 f_{h,c}=\ind_{\{c_{h-1}=c\}}+\ind_{\{c_h=c\}}
   \qquad(d=1,\ h\in\II).
\end{equation}
If \(d=-1\), every cap consists of ones so there are no fixed roots; set \(f_{h,c}=0\) and no cap-colour choice is needed. At levels outside \(\II\) set \(f_{h,c}=0\). Precisely the following optional root counts are feasible at each internal level:
\begin{equation}\label{eq:optional}
 0\le u_{h,c}\le N_{h,c}-f_{h,c},\quad
 u_{h,0}+u_{h,1}\le k_h,\qquad
 k_h=\begin{cases}1&d=1,\\2&d=-1.\end{cases}
\end{equation}
All these numbers are integers. The bin lists contain actual distinct roots, and Lemma~\ref{lem:reserve} proves joint realization on one path, including vertices from any ordinary cycle at that level. In particular a colour-wise count without the shared inequality in \eqref{eq:optional} is not sufficient.

\begin{theorem}[Exact joint integer optimization]\label{thm:integer}
For every \(t\ge2\) and \(R\in\Z_{>0}\cup\{\infty\}\), \(\res_R(t)\) equals the minimum over admissible cap-colour chains of the full-value minimum-cost integral flows specified below, with the trivial chain for \(d\le0\). A minimizing flow can be realized on one actual source path and a target matching in the sense of Definition~\ref{def:defect}. For \(R=\infty\), the outer joint minimization is solved by the dynamic program \eqref{eq:DP}, with at most \(2(U_0+1)(U_1+1)\) states per band, where
\[
 Z_c=\sum_h e_h N_{h,c},\qquad U_c=|Z_c|.
\]
\end{theorem}

\subsection{A network for a fixed cap-colour chain}
Fix a chain. Write \(P,N\) for the total positive and negative root populations. Use source \(S\), sink \(T\), one node for each nonempty bin, and dummy nodes \(A_*,B_*\). Parallel arcs of different costs are allowed. The following list specifies all arcs; costs are zero unless stated otherwise.
\begin{enumerate}
\item From \(S\) to each positive bin put capacity \(N_{h,c}\), and from each negative bin to \(T\) put capacity \(N_{h,c}\); also put \(S\to A_*\) of capacity \(N\), \(B_*\to T\) of capacity \(P\), and \(A_*\to B_*\) of capacity \(P+N\). Require the flow to have value exactly \(P+N\); all arcs incident on \(S,T\) then saturate.
\item For every permitted opposite-sign pair of bins \((h,c),(j,c)\) with \(|h-j|\le R\), put an arc from the positive bin to the negative bin of capacity \(P+N\). These are the pairing arcs.
\item From each positive bin to \(B_*\) put a generic free-root arc of capacity \(N_{h,c}\), cost one, and a fixed-reserve arc of capacity \(f_{h,c}\), cost zero. Symmetrically put the corresponding arcs from \(A_*\) into each negative bin.
\item For each internal positive-sign level add a node \(O_h\); put an arc from each bin of the level into \(O_h\) of capacity \(N_{h,c}-f_{h,c}\), and \(O_h\to B_*\) of capacity \(k_h\). At an internal negative-sign level put \(A_*\to O_h\) of capacity \(k_h\) and arcs \(O_h\to(h,c)\) of capacity \(N_{h,c}-f_{h,c}\) instead. These optional-reserve arcs have cost zero. Outside \(\II\) there is no optional node.
\end{enumerate}
Empty or zero-capacity arcs can be omitted. The single node \(O_h\) imposes the shared bound; it is not a means of transferring a paid root across colours.

\subsection{Proof of the network equality}
The integrality argument is standard minimum-cost flow theory \cite[Chapter III]{ffbook}; we recall it in this setting. All capacities and costs are finite integers. There is an integral full-value flow leaving every root free via the generic cost-one arcs. If a negative-cost residual directed cycle exists, augment by its maximal admissible amount. This amount is a positive integer and the nonnegative integer cost strictly decreases. The procedure terminates. With no negative residual cycle, the difference from any other feasible flow of the same value is a residual circulation decomposable into directed cycles; its cost difference is nonnegative. Thus the optimum attained is integral, even compared with all real feasible flows.

A physical solution gives such a flow. A paid pair uses one pairing arc; a free root uses a fixed-reserve, optional-reserve, or generic arc according to its designation. The dummy-to-dummy flow equals the number of paid opposite pairs. Both real and dummy populations saturate. Its cost is exactly the count of unreserved free roots.

Conversely take an optimum integral flow. Select actual cap representatives for the chain. Choose exactly the requested optional roots outside the fixed endpoints in every bin; Lemma~\ref{lem:reserve} realizes them on one common path, since the shared node enforces \eqref{eq:optional}. Choose the free roots requested by the fixed-reserve arcs from the corresponding fixed endpoints. Use all the selected optional roots for their own free-root arcs. If a bin had more generic free-root demand than the number of its remaining unreserved roots, some fixed endpoint at that bin would not have been used by its fixed-reserve arc. A generic unit could then be changed to a zero-cost fixed-reserve unit with all balances unchanged, contradicting optimality. Thus there are enough unreserved roots. Allocate them distinctly and assign the rest of each bin's actual roots to its incident pairing arcs. Saturation makes their count exactly the sum of the corresponding arc flows. Each resulting opposite pair is physically paid by its two target edges, using each target slot at most once and no slot of a literal mixed pair. Its cost is the integral optimum. This proves the equality for a fixed chain, and minimizing over all admissible cap-colour choices proves the first assertion of Theorem~\ref{thm:integer}. There is no assertion that two colour-wise optimizers can be combined.

\subsection{The unrestricted dynamic program}
For \(R=\infty\) one may pair any two opposite free roots of the same colour, without increasing the unreserved count. Thus some optimum has the maximum possible number of opposite pairs, leaving exactly \(U_c=|Z_c|\) free roots of the majority sign \(\epsilon_c=\sgn Z_c\) in each colour \(c\); choose either sign if \(U_c=0\). For a chosen reserve the number of these roots that can be covered is the smaller of \(U_c\) and the number of its roots having that colour and majority sign. Choose them first, fill remaining free demand from unreserved roots, and pair the remaining opposite roots. Hence
\begin{equation}\label{eq:Rinf}
 \res_\infty(t)=
 U_0+U_1-\max\sum_{c=0}^1\min\left\{U_c,\
           \sum_{h:e_h=\epsilon_c}(f_{h,c}+u_{h,c})\right\},
\end{equation}
where the maximum is over one joint chain and \eqref{eq:optional}.

Traverse bands in increasing order, using a dummy one-element colour set when \(d=-1\). If there are fewer than two bands, coverage is zero. Otherwise initialize a state \((c_b,0,0)\) at the first band \(b\) for each admissible colour. For the next band \(h\), choose its admissible colour \(c_h\) with \(c_{h-1}\) already stored in the state; this determines the fixed counts at the intervening internal level \(h\) by \eqref{eq:fixed}, or zero for \(d=-1\). Choose the optional counts jointly by \eqref{eq:optional}. With current covered counts \(x_c\), update
\begin{equation}\label{eq:DP}
 x'_c=\min\{U_c,\ x_c+\ind_{\{e_h=\epsilon_c\}}(f_{h,c}+u_{h,c})\},
 \qquad c=0,1.
\end{equation}
The next state is \((c_h,x'_0,x'_1)\). The final maximum of \(x_0+x_1\) over all reachable states gives the coverage in \eqref{eq:Rinf}. Endpoint levels are not processed.

As in the standard dynamic programming principle \cite{bellman}, the state keeps the necessary past information: the last cap colour for the next fixed counts and the two clipped totals for useful coverage. Future increments are nonnegative and independent of past choices except for these variables. Lemmas~\ref{lem:cap}--\ref{lem:reserve} ensure that each transition corresponds to actual jointly selectable roots, and each feasible chain and reserve produces this sequence of states. Clipping loses no possible useful coverage. Thus there are at most \(2(U_0+1)(U_1+1)\) states per band, with bounded transition choices since \(k_h\le2\). Predecessors recover an actual optimizing chain and requests. This proves the remaining assertion of Theorem~\ref{thm:integer}. For finite \(R\), the network and finite outer minimization still apply; no bound of this size for the outer finite-radius optimization is claimed.

\section{Quantitative consequences of the literal clock}
\begin{theorem}[Quadratic and dyadic quartic obstructions]\label{thm:threshold}
For every fixed \(R\in\Z_{>0}\cup\{\infty\}\), the quantities of Definition~\ref{def:defect} satisfy
\begin{equation}\label{eq:critical}
 |D(B(t))|\le \frac32D(t)_++(-D(t))_++\res_R(t)+O(1)
 \qquad(t\ge2),
\end{equation}
where the additive constant is uniform in \(t,R\). Moreover
\begin{align}
 \limsup_{t\to\infty}\frac{\res_R(t)}{t}&\ge\frac{M^2}{2},\label{eq:M2}\\
 \limsup_{j\to\infty}\frac{1}{2^{2j}}
             \sum_{t=2^j}^{2^{j+1}-1}\res_R(t)&\ge\frac{M^4}{28}.\label{eq:M4}
\end{align}
Therefore \(\res_R(t)=o(t)\), or the dyadically averaged estimate \(\sum_{N\le t<2N}\res_R(t)=o(N^2)\) along powers of two, suffices for half-density. More generally a uniform upper bound \(\res_R(t)\le\theta M^2t+o(t)\) with fixed \(\theta<1/2\) suffices. When \(R=\infty\), both little-oh criteria are necessary for half-density as well. No converse for finite \(R\) is asserted.
\end{theorem}
\begin{proof}
The real child run emitted by \(a\) has length \(K_a\) and sign \(s(a)=-(-1)^a\). With the notation of Theorem~\ref{thm:integer}, its stock obeys
\begin{align}
 Z_0+Z_1&=D(B(t))-\sum_{a<t}s(a),\label{eq:Zsum}\\
 Z_0-Z_1&=-\frac{\xi_0-\xi_t}{2},\qquad
       \xi_a=(-1)^{a+B(a)}.\label{eq:Zdiff}
\end{align}
The first identity follows by expanding \(D(B(t))=\sum_{a<t}K_a s(a)\) and writing \(K_a=1+\ind_{\{K_a=2\}}\). For the second, a letter-two root contributes \(s(a)(-1)^{B(a)}=-\xi_a\) to the colour difference. The sign \(\xi_a\) flips at precisely such a root, so its contribution is \(-(\xi_a-\xi_{a+1})/2\); sum over \(a<t\). The two correction terms have absolute value at most one.

Consider the sign of \(Z_0+Z_1\) (arbitrary if zero). Every payment uses one root of each sign and the same colour. Thus at least \(|Z_0+Z_1|\) roots of that sign remain free over both colours, even if one colour has the opposite majority. At most \eqref{eq:budget} such roots are in the official reserve. Apply this to an actual minimizing realization and use \eqref{eq:Zsum} to obtain \eqref{eq:critical}.

The uniform smooth-factor estimate of Cassaigne and Henry \cite[Proposition 5.1]{ch}, together with the complement symmetry of the ambient smooth language, gives
\[
 \frac{18749}{12500}(v-u)-O(1)\le B(v)-B(u)\le
 \frac{18751}{12500}(v-u)+O(1),\qquad M\le\frac1{6250}.
\]
Only \(M\le1/2\) is needed below. The latter also has an elementary proof: any three consecutive letters contain a one and a two, so \(M\le1/3\). Thus the quantitative implication is independent of the sharper external frequency estimate.

Every integer cut is within one of a value of \(B\), whose increments are one or two. Since \(D\) is 1-Lipschitz on the integers, choose actual cuts \(t_i\to\infty\) with \(|D(B(t_i))|/B(t_i)\to M\). Pass to a subsequence on which \(D(t_i)/t_i\to x\in[-M,M]\). Crucially \(B(t_i)/t_i=3/2+D(t_i)/(2t_i)\) exactly. Dividing \eqref{eq:critical} by \(t_i\) gives
\begin{equation}\label{eq:nonlinear}
 \limsup_t\frac{\res_R(t)}{t}
 \ge M\left(\frac32+\frac{x}{2}\right)-\frac32x_+-(-x)_+ .
\end{equation}
For \(x\ge0\) the right side is \(3M/2-(3/2-M/2)x\), minimized at \(x=M\) with value \(M^2/2\). For \(x\le0\) put \(u=-x\); it is \(3M/2-(1+M/2)u\), minimized at \(u=M\) with value \(M/2-M^2/2\), at least \(M^2/2\) because \(M\le1/2\). This proves \eqref{eq:M2}.

For the averaged estimate define on all integer cuts
\[
 F(t)=|D(B(t))|-\frac32D(t)_+-(-D(t))_+.
\]
The first term is 2-Lipschitz and \(z\mapsto(3/2)z_++(-z)_+\) is \(3/2\)-Lipschitz. Hence \(F\) is \(7/2\)-Lipschitz. By \eqref{eq:critical}, \(\res_R(t)\ge F(t)-C\) with fixed \(C\). The same extremal calculation as \eqref{eq:nonlinear} shows \(\limsup_t F(t)/t\ge M^2/2\). If \(M>0\), fix any \(0<b<M^2/2\); there are arbitrarily large integers \(T_0\) with \(F(T_0)\ge bT_0\). Let \([N,2N)\) be the dyadic interval containing \(T_0\). One side of \(T_0\) in this interval contains at least \((N-1)/2\) further integer cuts. Since \(b<1/8\), a one-sided segment from \(T_0\) of length \(L=\lfloor bT_0/(7/2)\rfloor\) fits there for all sufficiently large \(N\). On that segment, at integer distance \(u\) from \(T_0\),
\[
 \res_R(t)\ge bT_0-\frac72u-C .
\]
Sum over all \(L+1\) positions and use nonnegativity elsewhere:
\[
 \sum_{t=N}^{2N-1}\res_R(t)\ge
 (L+1)(bT_0-C)-\frac74 L(L+1)
 =\frac{b^2T_0^2}{7}-O(T_0).
\]
The error constant may depend on \(b\) but is independent of \(T_0\). As \(T_0\ge N\), this gives a limsup at least \(b^2/7\) after division by \(N^2\), along an unbounded sequence of dyadic intervals. Let \(b\uparrow M^2/2\) to obtain \eqref{eq:M4}; if \(M=0\) it follows from nonnegativity.

The three sufficient estimates follow from \eqref{eq:M2} or \eqref{eq:M4}. Conversely, if \(M=0\) and \(R=\infty\), pair as many opposites as possible independently in each target colour without a height constraint. A feasible source reserve exists; ignoring its credit gives an upper bound on the optimum of \(U_0+U_1=|Z_0|+|Z_1|\). By \eqref{eq:Zsum}--\eqref{eq:Zdiff}, this is at most \(|D(B(t))|+2=o(t)\), since \(B(t)\le2t\). The dyadic sum is then \(o(N^2)\) also. This proves the stated equivalences.
\end{proof}

\begin{remark}
As \(0\le\res_R(t)\le t\), the dyadic little-oh condition is equivalent to the assertion that for every \(\varepsilon>0\), only \(o(N)\) cuts \(N\le t<2N\) satisfy \(\res_R(t)>\varepsilon N\) along the powers of two. Counting the large summands proves one direction; in the converse direction split the sum at \(\varepsilon N\) and then let \(\varepsilon\) decrease to zero. No identity \(\res_1=\res_\infty\) for all cuts has been used.
\end{remark}

\section{Scope of the reduction}
The optimized count is a quantity attached to actual feasible matchings rather than a renamed signed prefix count. For example, at \(t=1783\) the literal sequence gives \(D(t)=-5\), \(D(B(t))=-4\), but the unrestricted optimum is zero: the three compulsory free runs are covered by a single designated reserve. At \(t=1001\) the values \(D(t)=-5\), \(D(B(t))=-9\) give optimum four; at \(t=845220\) the values are \(-16,80\) with optimum 66. These finite instances of \eqref{eq:Rinf} can be obtained by generating the actual prefix and its target colours. They are not asymptotic bounds.

The essential coupling is between neighbouring cap-colour choices and the two colours' shared optional quota at each height; unrequested connectors carry no reserve credit. Theorem~\ref{thm:integer} is not a new integrality theorem for abstract networks: it identifies this network as the exact optimization of feasible physical allocations. Theorem~\ref{thm:threshold} identifies an unavoidable quantitative obstruction if the density conjecture fails. Neither theorem supplies the converse upper estimate on the finite optima, and neither claims a single optimizing matching across all cuts or more than these two run-length rows.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\end{document}